\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\HH}{\mathcal H}

\newcommand{\core}{\mathcal C}
\newcommand{\code}[1]{\texttt{#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small RADIX P2 \quad $\cdot$ \quad Version 1 \quad $\cdot$ \quad 31 December 2026}\\[14pt]
{\LARGE\bfseries Exact round complexity and optimal test covers\\[4pt] for a structured membership search problem}\\[12pt]
{\large Atsuo Sadahiro}\\[3pt]
{\small ORCID 0009-0007-0245-0426}
\end{center}
\begin{abstract}
Can the sizes and multiplicities of available membership tests determine how many rounds are needed to attain the sequential optimum? We construct two systems on 786,432 targets with the same multiset of size--multiplicity pairs and sequential cost 31. One requires five rounds and the other two. For the first system we prove that the minimum worst-case test counts for one through five rounds are 296, 41, 34, 32 and 31. Its minimum one-round designs factor into 120 independent choices, giving $2^{232}$ labelled designs and $2^{216}$ distinct column sets. We determine the distribution of the number of replacements from any one of them. The second system attains the bounded-size one-round optimum of 65. Under the common size cap of 49,152, a two-round strategy of cost 31 must begin with 14 or 15 tests. Both splits occur in the second system. The proofs use counting bounds, explicit constructions and finite computations with integer certificates.
\end{abstract}

\section{The question and the results}
A test is a specified subset of a finite target set. Its answer records whether the unknown target belongs to it. A deterministic strategy chooses all tests of a round before receiving any answer from that round. The next batch and its size may depend on the full history. Let $D_r$ be the minimum, over strategies using at most $r$ rounds and always identifying the target, of the maximum total number of tests along a branch.

For a family of sets, a membership question about a point is such a test on the family. Exchanging the two answers of a test costs nothing. We orient every test toward its smaller side. We retain physical labels when counting designs, even when two labels give the same answers. A design is an unordered set of labels. Throughout, $\oplus$ denotes bitwise exclusive or.

\paragraph{A small example.}
Consider eight binary triples $(x,y,z)$. Two systems both ask $x$, $y$ and the two indicators of $x=i$ and $z=1$ for $i=0,1$. The fifth question asks $z$ in the first system and $x\oplus y$ in the second. Both have three tests of size four and two of size two, each with one label. Three tests are information-theoretically necessary. The first system achieves three in one round. The second asks $x,y$ together and then the appropriate conditional question. Three simultaneous tests would have to realize all eight words, so each column would have size four. In the second system the only three such columns ignore $z$. Thus the second system needs four tests in one round, achieved by the four common questions.

The basic failure of the size profile to predict the required number of rounds already occurs here. We ask how much the costs can differ when both systems need adaptation, and whether one can determine the entire sequence of optimal costs together with the structure of all optimal one-round designs. The following results give an explicit finite example.

\begin{theorem}\label{main}
For the RADIX test system $\HH$ of Section 2, the exact costs and one attaining schedule for each cost are as follows.
\begin{center}
\begin{tabular}{crrl}
\hline
Rounds available & $D_r$ & Saving & Batch sizes\\ \hline
1 & 296 & --- & 296\\
2 & 41 & 255 & $24+17$\\
3 & 34 & 7 & $15+2+17$\\
4 & 32 & 2 & $15+2+11+4$\\
$\ge5$ & 31 & 1 & $15+2+12+1+1$\\ \hline
\end{tabular}
\end{center}
\end{theorem}
The schedules spend the same number of tests on every target. Our lower bounds allow unequal branch costs. In particular, a competing strategy may acquire information about the group and the target within it in the same test.

\begin{theorem}\label{designs}
There are $2^{232}$ minimum labelled designs for $\HH$, giving $2^{216}$ distinct sets of answer columns. Each minimum design has exactly $3^{16}$ label-disjoint minimum alternatives. Each minimum column set has a unique disjoint minimum column set. More generally, fix a minimum design $L$ and count minimum designs $M$ by the number $|L\setminus M|$ of replacements. The generating polynomial is
\[
 (1+z)^{136}(1+3z)^{16}(1+z^2)^{48}(1+z^3)^{16}.
\]
For column sets replace $(1+3z)^{16}$ by $(1+z)^{16}$.
\end{theorem}

\begin{theorem}\label{control}
There is a test system on the same number of targets with the same multiset of pairs (size of a distinct test, number of labels realizing it) and with $D_1=65$ and $D_r=31$ for $r\ge2$. The system can be chosen to admit both schedules $(14,17)$ and $(15,16)$. For any system on $786,432$ targets with test sizes at most $49,152$, every two-round strategy of worst-case cost 31 has first batch size 14 or 15.
\end{theorem}

\paragraph{Relation to earlier work.}
In Damaschke's test hypergraph model \cite[Definition~1]{dam}, the efficient pairs are exactly the strict drops in $D_r$, including the starting value. Thus the first system has five efficient pairs and $r(\HH)=5$. Damaschke already constructs families requiring arbitrarily many rounds for test optimality \cite[Section~3]{dam}. The comparison here holds fixed both the sequential optimum and the complete size--multiplicity table. Repeating a column cannot improve a deterministic search strategy, since its previous answer can be reused. Multiplicity matters for counting physical designs and makes the matching condition more specific.

For a prescribed list of tests, one round gives the minimum test cover problem \cite{cover}. Our classification uses the equality cases of a bound specific to the incidence rules below. It yields the entire family of minimum covers, including their distances from each fixed optimum.

When all tests up to a given size are available, the one-round optimum is governed by the bounded separating system results of Katona \cite{kat} and Wiener, Hosszu and Tapolcai \cite[Theorem~4]{wht}. For our parameters the lightest 786,432 distinct words need 3,207,147 ones in length 64 and 3,161,255 in length 65. Only the latter fits the respective capacity of $49,152$ ones per column. The unrestricted bounded-size value 65 thus follows from their criterion. The adaptive formula attributed to Katona in \cite[Theorem~16]{bgpv} evaluates here to $16-2+\lceil\log_2(98,304)\rceil=31$. That reference allows at most one defective. We assume exactly one target and give a direct lower bound for this convention. Section 8 realizes both benchmark values on one prescribed list with the required multiplicities and determines all possible first batch sizes at the two-round optimum.

\paragraph{Proof structure.}
Section 3 gives the equality conditions for one round. Section 4 constructs all other schedules and proves the sequential bound. Sections 5--7 rule out smaller budgets at two, four and three rounds, respectively. We treat four rounds first to introduce residual search. Section 8 gives the comparison construction. Appendix A describes the certificate checks and their dependencies.

\section{A finite specification of the instance}
The motivating catalogue is derived from the 321,024 optimal threshold representations studied in \cite{p1}. There the objects being reconfigured are individual representations. Here a target is a set of representations, and a test asks whether a specified representation belongs to that set. In the catalogue used here each target has one exceptional point. Each target deletes 50 of 291,840 ordinary points and adds one exceptional point. We identify labelled targets, including distinct targets related by symmetries. We give a direct definition of the resulting search problem so that no completeness theorem for the originating catalogue is required. The supplement checks the correspondence with the stored catalogue.

A target is $(j,x,c)$ with $0\le j<48$, $x\in\{0,1\}^{10}$ and $c$ one of the 16 rows below. A group fixes $j$ and has $n=16,384$ targets. We use local slot numbers to specify the action of a test in a group. The symbol $*$ means constant one. Unlisted groups return zero. A free slot reads $x_i$ or its complement.
\begin{center}\small
\begin{tabular}{c|rrrrrrrrrr}
$i$&0&1&2&3&4&5&6&7&8&9\\ \hline
$x_i$&0&1&27&30&33&34&35&25,57&28,60&31,63\\
$1-x_i$&4&5&59&62&65&67&66&26,58&29,61&32,64
\end{tabular}
\end{center}
The remaining variable slots read a column of the core $\core$. In order, the column labels are
\[
14,15,16,18,19,20,21,22,23,\quad 46,47,48,50,51,52,53,54,55.
\]
Each of the following strings is one row, read across all 18 columns.
\begin{center}\small\ttfamily
\begin{tabular}{llll}
000000000111111100&000000100111111000&000001001111001100&000010010111010100\\
001001000111001100&001001100111001000&010010000111010100&010010100111010000\\
111001000001001100&111001100000001001&111001100001001000&111010000010010100\\
111010100000010010&111010100010010000&111111000000000100&111111100000000000
\end{tabular}
\end{center}

\paragraph{Test rules.}
Put $V(j)=\{24\lfloor j/24\rfloor+(j\bmod 8)+8i:0\le i<3\}$. For $k\in V(j)$ distinct from $j$, let $\rho_k(j)$ be the zero-based rank of $j$ in the increasing list $V(j)\setminus\{k\}$. A tuple of groups followed by a tuple of slots pairs them in order. Each rule has multiplicity one unless specified.
\begin{enumerate}
\item For every $j$, take $*$ on $j$ with multiplicity 10, and separately slots 14 and 46 on $j$. On $(j\oplus2,j\oplus4,j\oplus6)$ take all stars with multiplicity three.
\item For each even $j$ on $(j,j+1)$ take two stars with multiplicity seven, the four tuples $(s,s\oplus1)$ for $s\in\{0,1,4,5\}$, and $(s,s)$ for $s\in\{18,19,20,21,50,51,52,53\}$.
\item On each distinct triple $V(j)$ take all stars with multiplicity three, and separately a common slot $s$ for each $s\in\{31,32,33,63,64,65\}$.
\item For every $j$ and $t\in\{0,32\}$ take a test acting as $*$ on $j$, slots $27+t,30+t$ on $j\oplus2,j\oplus4$, and $34+t+\rho_k(j)$ on each other $k\in V(j)$.
\item For every $j$ and $a\in\{0,1,32,33\}$ take slots $(15+a,22+a,25+a,28+a)$ on $(j,j\oplus1,j\oplus2,j\oplus4)$.
\end{enumerate}
These rules yield 1,608 labels and 904 distinct slot descriptions. Equal free slots in different positions of the catalogue explain why there are only 872 distinct answer columns. No test has more than $3n$ positive answers. We refer to the groups on which positive answers are possible as the support. When proving a lower bound we may remove constant tests, repeated tests and questions determined by earlier replies. A deleted answer can always be supplied to the remainder of the strategy. This reduction is for cost bounds only. The labels remain distinct in Theorem~\ref{designs}.

\section{All optimal one-round designs}
After any history the surviving targets of a group, if nonempty, form a product of free bits and a subset $S$ of core states. Let $c(S)$ be the minimum number of core columns separating $S$. If $f$ free bits remain, the one-round cost within the group is exactly $f+c(S)$. Indeed, varying just one factor forces its separate identification and the union of the factorwise solutions suffices. All $\binom{18}{6}=18,564$ projections onto six columns fail to distinguish all core rows. The seven slots $15,16,19,20,21,47,48$ suffice.

\paragraph{Equality in a counting bound.}
Give a test, in each group, the weight of the factor it reads. Constants have weight zero. The weights for the ten bits, in order, are
\[
(6,6,3,3,4,3,3,0,0,4),
\]
and a core slot has weight six. The rules give total test weights $0,6,12$ on respectively $840,96,672$ labels. A design $L$ must satisfy
\[
12|L|\ \ge\ \sum_{q\in L}\mathrm{weight}(q)\ \ge\ 48(32+7\cdot6)=3552.
\]
Thus 296 tests are necessary. At equality every selected test weighs 12, each positive-weight bit is read exactly once in each group, and each group uses exactly seven separating core columns.

\paragraph{Factoring the equality conditions.}
The table gives the independent choices. The last two columns count options per location, first with physical labels and then by answer columns.
\begin{center}
\begin{tabular}{lrrrr}
\hline
Family & Locations & Tests chosen & Labels & Columns\\ \hline
A, bits 0 and 1 &48&1&2&2\\
D, bit 4 &16&1&2&2\\
D, bit 9 &16&1&4&2\\
B, bits 2,3,5,6 &16&3&2&2\\
C, core pairs &24&7&32&32\\ \hline
\end{tabular}
\end{center}
For A and D, collect tests with the same list of group and bit indices, disregarding polarity. These lists partition the corresponding requirements. Choose one test per list. For B, call the group with the star the centre. Exactly one test at each centre is forced by bit 2, which is read at the centre shifted by $\oplus2$. This also covers bit 3. At a fixed member of a vertical triple, the other two centres read different bits among 5 and 6 precisely when their rule 4 offsets $t$ agree. Indeed their ranks are 0 and 1, and adding 32 interchanges the two bits and reverses polarity. Thus all three offsets agree. Switching the common offset changes all three tests.

\paragraph{The five choices inside a core pair.}
Fix $(2u,2u+1)$. The 16 tests reading core columns on this pair are indexed from 0 to 15. The first eight read the same slot on both sides. The final eight arise from rule 5, with the two possible centres taken in order.
\[
\begin{array}{c|rrrrrrrr|rrrr|rrrr}
i&0&1&2&3&4&5&6&7&8&9&10&11&12&13&14&15\\\hline
2u&18&19&20&21&50&51&52&53&15&16&47&48&22&23&54&55\\
2u+1&18&19&20&21&50&51&52&53&22&23&54&55&15&16&47&48
\end{array}
\]
For each side and each pair of core rows, form the set of indices where they differ. A choice must meet all these sets. We claim that the seven chosen indices consist of one member of each of
\[
 \{1,6\},\quad\{2,5\},\quad\{3,7\}
\]
and one pair from each of
\[
 \big\{\{8,14\},\{10,12\}\big\},\qquad
 \big\{\{9,15\},\{11,13\}\big\}.
\]

Here are details of the small finite check. The two-element difference sets are $\{3,7\}$ and the edges of the cycles
\[
 8,10,14,12,8 \qquad\text{and}\qquad 9,11,15,13,9.
\]
Consequently the selected subset $H$ of indices 8 through 15 covers both cycles and has size four to six. For each such $H$, discard difference sets meeting $H$ and intersect the rest with $\{0,\ldots,7\}$. Let $m$ be the minimum size of a set hitting these intersections. Counting $H$ by $m$ gives
\[
\begin{array}{c|rrr}
 |H|&4&5&6\\\hline
 m=2&0&0&8\\
 m=3&4&16&12
\end{array}
\]
This table uses only the $2\binom{16}{2}$ row comparisons. For each cover, try subsets of the first eight indices in increasing cardinality until every remaining intersection is hit. Only $|H|=4$ fits the seven-test budget. Such a cover chooses opposite vertices on each cycle, giving the two pair choices above.

For each of these four covers the inclusion-minimal remaining intersections are
\[
 \{3,7\},\ \{1,2,5,6\},\ \{1,4,6\},\ \{0,1,6\},\
 \{2,4,5\},\ \{0,2,5\}.
\]
After hitting $\{3,7\}$, missing either $\{1,6\}$ or $\{2,5\}$ would force both 0 and 4, leaving $\{1,2,5,6\}$ unhit. The three binary choices displayed above are therefore necessary and sufficient. This proves the count $2^5=32$. The supplement also checks all $\binom{16}{7}$ subsets directly at each location.

\paragraph{Why the local choices combine.}
For either centre, one even and one odd index of rule 5 are selected. Their outside reads are complementary on bit 7 at the centre shifted by $\oplus2$ and on bit 8 at the centre shifted by $\oplus4$. Thus every group receives both zero-weight bits. Together with the positive-weight factors this separates every pair of targets within a group.

For groups $j\ne k$, the B test centred at $j$ separates them whenever $k$ is outside its support. The only remaining possibilities are $k=j\oplus2$, $k=j\oplus4$ or $k\in V(j)$. These account for $48\cdot4/2=96$ unordered pairs. In the first case take the C location containing $j\oplus4$ and in the other cases take the one containing $j\oplus2$. Its outside reads on $j$ are complementary and every test at that location vanishes on $k$, by rule 5 and the aligned-pair rule. Thus every combination works, without coordinating choices between locations.

\paragraph{Counting replacements.}
The 120 locations use $48+16+16+48+168=296$ tests. Their labels are disjoint, and the slot table shows that distinct locations share no answer column. Indeed identical columns must have identical positive-weight group and factor lists. Those lists determine the location, and the core columns are distinct. At each bit-9 location slots 31 and 63 agree, as do 32 and 64. These are the only identifications among the local options. Hence every minimum column set has exactly $2^{16}$ labelled realizations.

The A and bit-4 locations and the three singleton choices per core pair give $48+16+3\cdot24=136$ binary choices changing one test each. At the 16 bit-9 locations there are three other labels but only one other column. The two cycle choices per core pair change two tests each, and each B choice changes three. These changes have disjoint supports in the set of tests. Multiplication gives the polynomials of Theorem~\ref{designs}. Evaluation at one gives the two totals. The coefficients of $z^{296}$ count the disjoint alternatives, and those of $z$ give 184 single-label and 152 single-column replacements, respectively. This also proves the first row of Theorem~\ref{main}.

\section{Constructions and the sequential bound}
To locate a group in one batch, partition the groups by $(\lfloor j/24\rfloor,j\bmod2)$. In each of the four components, write the indices as $a+8u+2v$ with $a\in\{0,1,24,25\}$ fixed, $0\le u<3$, $0\le v<4$. Use the three vertical triples for $v=0,1,2$ and the three horizontal triples obtained by omitting position $v=u$ from row $u$. A diagonal position activates only a column and a last-column position activates only a row. All other positions activate a unique row and column. Thus 24 tests locate the group. Another 17 tests identify the local target.

With two locator rounds, test 15 of the 16 vertical triples, then test the first two singleton groups of the indicated triple. This costs $15+2$. A known group admits the following three schedules, reading all ten free bits in the first local round.
\begin{itemize}
\item In one round read the seven core slots of Section 3.
\item In two rounds read slot 21, then $(15,16,19,20)$ on zero or $(19,20,47,48)$ on one.
\item In three rounds read $(19,21)$. For outcomes $00,01,10,11$ respectively use triples
$(16,15,20)$, $(15,48,16)$, $(16,20,15)$, $(47,16,20)$. A triple $(a,b,c)$ means read $a$, then $b$ on one or $c$ on zero.
\end{itemize}
Direct substitution in the core table verifies all three schedules. For the two-round local lower bound, a four-test solution of the core would have to split 16 states into $2^b$ equal cells in its first $b$ tests, each separable in $4-b$ columns. Testing all $0\le b\le4$ excludes this. Independent free bits add their number to the cost: after the first batch the untested bits are still independent for every core outcome.

The all-zero path of any strategy leaves at least $48n-15(3n)=49,152>2^{15}$ targets after 15 tests, even if tests are selected sequentially. It therefore needs at least 31 tests. This proves the final row of Theorem~\ref{main}.

\section{Two rounds require 41 tests}
Suppose that the first batch has $k$ tests and the last has budget $t=40-k$. Say that $2u$ and $2u+1$ form an aligned pair. For groups sharing a first reply, take an inclusion-minimal separating subfamily of the last batch within each surviving group. Each such subfamily reads each free bit at most once.

\paragraph{Sharing limits.}
For two groups from different aligned pairs, the two subfamilies share at most four tests. To check this, restrict to tests varying in both groups. If they only read free bits, one side uses at most four distinct bits. Otherwise no test reads two cores and at most four free bits in total occur across the two sides. For aligned groups at least eight bits on each side cannot be read by a test varying on the other side. No test touches both the first 24 groups and the last 24 groups. These checks use all 1,128 pairs. Consequently, if $m$ groups in different pairs share a first reply and have residual fixed costs $f_i$, then
\[
t\ge\sum_i f_i-4\binom m2.
\]

\paragraph{Charging tests and replies.}
The local test types are constant one, free bit, and the core types $R,H,U,B,T$. Their core column sums are respectively $1,10,2,8,8$, with $T$ reserved for slots 21 and 53. Give the seven types weights $(2,1,2,2,3,3,3)$ in the order just given. Constant zero costs zero. Each test earns at most six units. For $k\le13$ there are at least $48-3k$ groups of charge below two. On all zeros each has fixed cost at least 16. For $1\le k\le13$, five from distinct pairs require $80-40=40>t$. For $k=0$, select three distinct pairs in each half and one group per pair, requiring at least $2(48-12)>40$. For $k\ge29$, information within each group requires $48(14-t)\le4k$, which fails.

For each remaining $k$, charge a group of weight below four for certain possible replies. Count only replies leaving local cost at least $f_0$. Give four units to the zero reply and $w$ to each reply with a single one at a constant-one, free or $H$ position.
\begin{center}
\begin{tabular}{crrrrr}
\hline
$k$&$f_0$&$w$&Zero multiplicity $Z$&Per-test bound $M$&Max.\ $4Z+kM$\\ \hline
14--16&14&2&4&10&176\\
17--21&14&2&2&8&176\\
22--23&14&2&1&8&188\\
24--26&13&1&1&7&186\\
27--28&13&0&1&6&172\\ \hline
\end{tabular}
\end{center}
\begin{lemma}\label{light}
Every group earns at least four units in total, or admits a reply for which the last batch cannot fit in the budget.
\end{lemma}
\begin{proof}
Ignore locally constant zeros. We need only groups of initial weight below four. The fixed costs of the core after a single column, computed by projecting the 16 rows in Section 2, are
\[
\begin{array}{c|ccccc}
 & R&H&U&B&T\\ \hline
0&6&4&7&5&4\\
1&0&5&1&5&4
\end{array}
\]
If there is a core column, it is the only one. It may be accompanied by a single free read only in types $R,H$. The zero reply has cost at least 14 except for $H$ with one free read. In that case its cost is 13, sufficient when $k\ge24$. For $k\le23$ the reply positive only at $H$ has cost $9+5=14$, earning two units on top of three.

A constant one can occur only by itself or with one free read. The single-one reply then has cost 17 or 16, respectively. In the first case feasibility forces $k\le23$ and hence $w=2$. In the second case $k\le24$ and $w\ge1$.

Finally consider at most three free reads. If zero is possible it leaves cost at least 14. Otherwise both signs of one bit occur. With two reads there are two single-one replies of cost 16, so feasibility implies $k\le24$. With three reads there is a single-one reply of cost at least 15: select the less frequent sign if all three read the same bit, or set the other bit's reply to zero. Then $k\le25$ is necessary. The bonuses cover the respective deficits of two and one.
\end{proof}
The companion enumeration also checks all 3,907 multisets of weight below four, allowing repeated local slots.

The sharing inequality excludes three distinct aligned pairs for $k=14$ through 16, and two for $k\ge17$. At $k\ge22$ even an aligned pair cannot share a counted reply: one group still has at least $8-3=5$ private bits in addition to the other's cost. This gives $Z$. Assign each single-one charge to its positive test. On supports of size at least three, eligible positions all have the same parity, so at most one group per aligned pair can be charged. On smaller supports use the support size as an additional cap. Taking the maximum over the test rules gives $M$, including the test's original weight. Thus the necessary $192\le4Z+kM$ fails throughout. The tightest comparison is at $k=23$. Here $t=17$, and two aligned groups cannot both be counted on the same reply because $14+5>17$. Thus $Z=1$. At most one single-one bonus of two is available per test, in addition to its charge of at most six. The total is at most $4+23\cdot8=188$. At $k=21$ the same private-bit estimate gives equality with $t=19$, so we retain the weaker cap $Z=2$ there.

\section{Four rounds require 32 tests}
We give the four-round argument first because it introduces the residual search used in the certificates. Call tests of mass $3n$ large. They are star triples or rule 4 of Section 2. Tests of mass $2n$ are aligned pairs of stars. All others have smaller mass.

Assume a budget of 31. Along the first 15 zeros at most $4n$ targets may remain. The tests must be 15 large tests with overlap loss at most $n$, or 14 large tests and one disjoint aligned pair, all positive sides disjoint. Five large tests in one component already lose $3n$. Within a component there are 40 large descriptions. Of their $\binom{40}4=91,390$ four-subsets, five leave no target and 108 leave $n$ targets. The others leave more than $n$. The five complete covers consist entirely of star triples.

If the first round has at least 16 tests, any 15 of its first 16 must pass this constraint. With an aligned pair present, the 15 large tests have component counts $4,4,4,3$. Omitting one from the last component forces three complete covers disjoint from the aligned pair, although its endpoints occupy two components. With only large tests the counts must be $4,4,4,4$. At least one component is completely covered, since omitting a test elsewhere leaves total overlap at most $n$ on the three intact components. An answer positive on just one triple of that cover leaves $3n$ targets after 16 tests, exceeding the remaining capacity $2n$.

Suppose instead that the first round has at most 15 tests. Follow the zero branch to the fifteenth answer, including later batches as necessary. If this cuts a batch in two, let the algorithm redesign its suffix on seeing the prefix. Even with this advantage it has at most three batches and 16 tests left.

\paragraph{Reduction to one or two components.}
The components have 12 groups each and no component can receive five large tests. Thus 15 large tests have distribution $(4,4,4,3)$. Restrict the target to the component with three tests. A successful strategy on the original cell would still work on this subset. Of the $\binom{40}{3}=9,880$ triples there, 1,940 leave at most $4n$ targets. Exactly 22 residual sets arise twice and 1,896 arise once. This gives 1,918 states.

With an aligned pair, disjointness forces the components containing its endpoints to receive at most three large tests apiece. Hence the distribution is $(4,4,3,3)$, with the first two components covered completely. On each remaining side the three large tests leave $3n$ targets including a specified intact group. Delete this group to account for the pair. There are 21 distinct remainders for each of the 12 possible endpoint positions on either side. The sides are ordered, giving $12\cdot21^2=5,292$ indexed cases. We check equality of the sets of projected slot descriptions under translation, both for individual components and for the two halves of 24 groups. Thus the same argument applies in all positions, including for subsequent tests crossing component boundaries.

Different deleted endpoints can give the same surviving set. With group labels retained in the representative half, the numbers of states occurring once, twice and four times are respectively 1,032, 594 and 768. Their weighted sum is 5,292. The pair cases therefore contribute 2,394 distinct states, each meeting both components. Together the two reductions give 4,312 different states in the chosen coordinates. No further symmetry reduction is needed.

\paragraph{Residual rejection procedure.}
Represent a cell by a list of group identifiers and bit masks of surviving rows. At budget $h$ and $s$ rounds reject a cell of size greater than $2^h$ or a group requiring more than $h$. Within a group use $f+\lceil\log_2 |S|\rceil$, strengthened to $f+5$ for a full core with two rounds and $f+c(S)$ with one. In the last round also require the cost of each group plus the other's unread private bits to fit. Here a bit is private relative to a second group if no test reading it varies on that group's surviving targets. Each such bit needs its own test outside a minimal separating family for the second group. The sum of the two costs minus the number of tests varying in both is another lower bound. Indeed, take minimal local separating subfamilies in the proposed last batch. Their intersection contains only tests varying on each side, and their union must fit in the batch.

For earlier rounds enumerate batches by adding tests in fixed order. Omit constant splits and duplicate bipartitions. A test that splits no current cell is redundant. At each partial batch apply the capacity and local bounds with the unused budget and up to $s$ remaining rounds. These relax the requirement to complete the batch without adaptation. At a batch boundary all cells must pass recursively with $s-1$ rounds. In particular we may check either outcome of any proposed batch member first, spending one test and allowing the remaining tests to depend on this answer. Every feasible batch survives this check in any order. A single group passing its local bound may be accepted immediately. Thus acceptance can be inconclusive, whereas rejection proves impossibility by induction. Both implementations reject all 7,210 indexed cases. Their counts by remaining size are
\[
\begin{array}{l|rrr|r}
 & 49,152 & 57,344 &65,536&\text{total}\\\hline
15\text{ large} &100&336&1,482&1,918\\
14\text{ large plus a pair}&0&0&5,292&5,292
\end{array}
\]
Counts in the second row include the choice of aligned position. This proves the fourth row of Theorem~\ref{main}.

\section{Three rounds require 34 tests}
Suppose there is a budget of 33. Write $j$ for the first batch size. Each group has $2^{14}$ candidates and at most $33-j$ tests left, so it needs at least $j-19$ varying first tests. Hence $48(j-19)\le4j$, giving $j\le20$. The number of candidates consistent with each first reply is bounded by a capacity of $d=2^{19-j}$ in group units. The zero reply and the $j$ single-one replies use at most $(1+j)d$ units. Counting ones with multiplicity yields $2(48-d)\le j(3+d)$, ruling out $18\le j\le20$.

\subsection{Certificates for two remaining rounds}
Restrict the surviving instance to full groups, halves or quarters with one or two bits prescribed, and residual groups with a single $R$ or $H$ slot set to zero. Discarding other candidates can only help the searcher. Write $m$ for the number retained, $a$ for the number of halves and $z$ for the combined number of quarters and residual groups. Let the remaining budget be $17+h$ and the next batch size be $k$. Usually $h=16-j$.

\begin{lemma}\label{impact}
One has $(m-4)k\le(1+h)m+a+2z$.
\end{lemma}
\begin{proof}
Let $J$ be the core columns read in the batch in one group. The reduction from seven to the largest fixed cost of a resulting core cell is at most
\[
 |J|+1+{\bf1}_{J\cap E\ne\varnothing},
 \qquad E=\{14,19,20,21,46,51,52,53\}.
\]
For a residual group replace the additive constant 1 by 3 and enlarge $E$ by $18,50$. These finite inequalities follow by enumerating $J$ until the bound reaches seven, evaluating $c(S)$ on every nonempty cell. The enlargement matters, for example after zero on slot 15 with $J=\{16,50\}$. The number of groups in which one test varies plus the number in which it reads a designated slot is at most four by the test rules. Summing the savings, including previously known bits, gives $m(k-h)\le4k+m+a+2z$.
\end{proof}

For a reply possible in group $i$, let $a_i$ count previously prescribed bits and $e_i$ be $17+h-k$ minus the final local cost. Reject negative slack. For every pair of groups at least six free bits on each side are private, meaning no test reading them varies in the other group. At most $k$ of the combined private bits can be learned in this batch. If a reply occurs in both groups, each group's slack must pay for the other's remaining private bits. Thus
\[
(e_i+a_i)+(e_l+a_l)\ge12-k.
\]
Mark replies with $e_i+a_i\le\lfloor(11-k)/2\rfloor$. A marked reply cannot be marked in a second group. At most $\binom{k}{t}$ marks of weight $t$ are available.

Here a mark is attached to an entire reply word. Two groups may share an unmarked reply or even a reply marked in only one of them. The restriction is solely on the number of marks per word.

For each group record its seven test counts from Section 5 and the numbers of marks by weight. Assign nonnegative integer prices $p$ to the counts and $w_t$ to the marks. Let $L_0,L_1,L_2,L_R$ be the minimum scores for full, half, quarter and allowed residual groups. Let $M$ bound the sum of test prices per question on the retained groups. The certificate rejects when
\begin{equation}\label{cert}
\sum_i L_{\mathrm{type}(i)}> kM+\sum_{t=0}^k\binom{k}{t}w_t .
\end{equation}

\paragraph{Coverage of local profiles.}
Fix any actual batch and a retained group. Each variable core slot occurs in only one distinct test description at this group. Each free bit occurs at most twice in either polarity. These statements follow by listing the slots of the five rules, with duplicate labels dropped. In particular, 25 and 57 give the same polarity of bit 7, while 26 and 58 give its opposite. On an already restricted group, a previously excluded core column is constantly zero. A prescribed free bit can contribute at most two constant ones. A local constant zero may be dropped from the price and from the local word, keeping the global length $k$ for the binomial capacities. Dropping fixed zero positions preserves the weight and distinctness of words within the group. Test prices on all remaining incidences are bounded by $M$ because they form a projection of an actual test. Thus the enumeration below includes a representation of every realizable local batch. It can also allow mutually incompatible choices across groups, which only weakens the lower bound.

To reproduce the minima, project the allowed core states on each subset of at most $k$ slots. Record the number of ones and the fixed cost in each cell. For a free bit read in two orientations with multiplicities $u,v$, multiply the reply enumerator by $X^u+X^v$, allowing $0\le u,v\le2$ and $u+v>0$. A constant one contributes $X$. Prescribed bits may account for at most $2a_i$ constant ones charged as free tests. Constant zeros may be omitted from the charge. Combine independent factors, discard batches violating any local bound, and count only the marked coefficients for the reply score. Allowing extra local possibilities lowers the minima safely. The files \code{bounds.csv}, \code{proof.csv}, \code{cert.csv} and \code{cert2.csv} in stage 149 give the integer witnesses. An impossible group type is assigned minimum score $+\infty$ and dropped when taking a minimum over types. Omitted trailing prices are zero. The last two columns of \code{cert.csv} double both sides of the comparison.

\subsection{The first fourteen tests}
On the zero path assign one unit to each free-bit read and two to each core read or constant one. The total is at most six per test. Retain groups charged zero or one with weights one and one half, respectively. The sum $W$ is at least $48-3j$.

If $j\le13$, continue to 13 zeros and allow redesign of the unasked suffix. There are at most two rounds left. Now $h=3$, $W\ge9$ and Lemma~\ref{impact} gives $k\le7$. Indeed $m\ge9$ and $a\le2(m-9)$, so $(m-4)k\le6m-18<8(m-4)$. The eight \code{prefix13} rows use $9\min(L_0,2L_1)$ on the left of (\ref{cert}).

For $j=14$, $W\ge6$. If $W=6$, every question uses six units and no group receives more than two. A non-large test of charge six leaves an $R$ residual. If a large mixed test occurs and all tests are large, its four bit reads either leave four halves or one is met by a second read. In the latter case retain a quarter, restricting a half further if necessary. Opposite readings of the same bit would require a common touched group with a star, exceeding two units there. This last implication is checked for every pair of large tests.

Except for a disjoint cover of 42 groups by star triples, the bound of Lemma~\ref{impact} gives $k\le7$, using one additional residual or quarter if only six full groups were counted. For clarity, if $m\ge7$ full or half groups alone are retained then $a\le2(m-6)$, so $3m+a\le5m-12<8(m-4)$. With just six such groups all must be full. Adding one quarter or residual gives $m=7$ and $3m+2=23<24$. For $k\le4$ the certificate uses $6\min(L_0,2L_1)$. For $5\le k\le7$ it uses
\[
 6L_0+\min\{L_0/2,\ 4(L_1-L_0/2),\ L_2,\ L_R\}.
\]
Here $2L_1\ge L_0$. The four terms cover $W\ge6.5$, four halves, an extra quarter and an extra $R$ residual. For example, at $k=5$ the doubled comparison is $440>436$.

\paragraph{Six untouched groups.}
In the exceptional cover each star triple lies in one component. From 12 groups in each component we have removed a multiple of three. The six remaining groups therefore lie in one component or split three and three across two. Lemma~\ref{impact} gives $k\le9$. For $k\le2$ each group has a marked reply by the local two-round lower bound of 15, which gives slack at most four on a worst reply. There are too few replies. For $k=3,4$ use the general six-group rows of \code{bounds.csv}. For $5\le k\le9$ use class A if no aligned pair occurs, or class B if each component contains at most three groups. These restrictions give smaller per-test price bounds by projection.

\begin{lemma}\label{exception}
Six untouched groups in class B cannot be identified by five tests followed by fourteen tests.
\end{lemma}
\begin{proof}
Use prices $p=(18,12,10,20,27,27,27)$ and $w=(18,13,0,0,0,0)$. The minimum local score is 58. The upper bound is $5\cdot54+18+5\cdot13=353$, exceeding $6\cdot58$ by five. This is the only required comparison for which the linear bound alone fails.

Under the class B restriction a score above 48 for a test is possible only for three stars, two free reads with one $R$ and one $H$, or two equal types from $U,B,T$. Each gives 54. Thus all tests must score 54 and all six priced marks must be used. Each group scores between 58 and 63. Write $s$ for its number of stars, $z$ for its zero mark and $o$ for its number of marks with a single one. For clarity the following is the full projection of the feasible local profiles of score at most 63 onto $(s,z,o)$, with the scores that occur.
\[
\begin{array}{ccc|l@{\qquad}ccc|l}
s&z&o&\text{scores}&s&z&o&\text{scores}\\\hline
0&0&0&58,60&1&0&0&58,62\\
0&1&0&58,62&1&0&1&58,61,63\\
0&1&1&58,61,63&2&0&0&63
\end{array}
\]
The 15 profiles before this projection are supplied in \code{exception.csv}. Among the displayed possibilities, a score of 58 with $o=1$ always includes exactly one $T$, as does the last entry with $s=2$.

Exactly five groups have $o=1$. They contribute four or five stars, since only one group can have $z=1$. The sixth contributes at most two. The star total lies between four and seven and is divisible by three, so it is six. If the five groups contributed five stars, the remaining group would need both a zero mark and a star, which is impossible. Thus the sixth group has two stars and scores 63, exhausting the excess of five. The other five score 58. Every group consequently reads one $T$. There are two triple indicators and three paired $T$ tests.

Each group can answer zero on its $T$ column and then needs $10+4=14$ last tests. These replies are all marked, and the three $T$ positions are zero on every such reply. Only two indicators remain to distinguish six marks, a contradiction.
\end{proof}

\subsection{Triple obstructions}
We need two local facts about two rounds. A vertical triple still requires more than 18 tests even if one group has lost a single core state through an $R$ zero. A horizontal triple requires more than 17.

\paragraph{Vertical triples.}
On a vertical triple every test reading a core column vanishes on the other two groups. In the first of the two remaining rounds write $p_i$ for the numbers of such tests, $P=\sum p_i$, and $s$ for the number of other tests. The local lower bounds are 15 on each full group and 14 on the restricted group, the latter by cardinality. Thus $P-p_i\le3,3,4$ respectively, and in particular each $p_i\le3$.

For each choice of core tests record the largest residual fixed core cost $v_i$ and the cost $z_i$ in the all-zero core cell, marking that cell absent if empty. If $f_i$ distinct free bits are read, then
\[
 10-f_i+v_i\le18-P-s,\qquad s-f_i\le d_i:=8-P-v_i.
\]
Reject negative $d_i$. Given the zero core reply, group $i$ realizes $2^{f_i}$ words on the other $s$ tests, a fraction at least $2^{-d_i}$. Consider two groups with feasible core zero. If they share a word, the final batch needs both private core costs and at least $12-s$ remaining private bits. Thus $z_i+z_l+P>6$ forces disjointness. In any pairwise disjoint collection these fractions must sum to at most one.

For each of the four possible excluded $R$ slots, group choices by the ordered counts $p_i$ and the cost pairs $(v_i,z_i)$. Of 3,003 such records, 2,909 fail locally, 92 fail on a pair and two require all three fractions in this check. The latter give $(d_1,d_2,d_3)=(1,1,2)$ and $(1,1,1)$, with sums $5/4$ and $3/2$. In the first case no individual pair exceeds one. This proves the obstruction also for a full triple by restriction.

\paragraph{Horizontal triples.}
The 48 horizontal projections agree up to permutations of the three groups. Use $(0,2,4)$ as representative. Remove constant tests and complement any two-group indicator to get the remaining group's indicator. Call a test unary if it vanishes off one group and reads a variable there. Let $B$ contain all non-unary tests, including group indicators. There are $p_i$ unary core tests in group $i$, with $P=\sum p_i$.

A unary free read of a bit also read by another first-batch test may be replaced by the group's indicator. When the target is in that group the other read gives the bit, with its known polarity. Outside it the original unary answer is zero. Repeating and dropping redundant indicators preserves feasibility. Now each remaining unary free read uses a bit read nowhere else in this batch. Let $u_i$ be their counts and $u=\sum u_i$.

\paragraph{Restricting the replies.}
Take the branch on which all $u$ unary free reads vanish. In each group this fixes exactly $u_i$ independent bits, with every other first-batch outcome in that group still possible. Put $h=17-|B|-P$. The true final budget is $h-u$. On any surviving cell, write $g_i$ for the fixed cost within group $i$ calculated with these $u_i$ bits left free. For two groups $i,l$ sharing a reply, let $b_{l|i}$ count bits of $l$ unread by $B$ that are private relative to $i$. The original strategy must satisfy
\[
 g_i-u_i\le h-u,\qquad
 (g_i-u_i)+(b_{l|i}-u_l)\le h-u.
\]
The second inequality follows because fixing $u_l$ bits removes at most $u_l$ private obligations. Since $u_i+u_l\le u$, the necessary tests are simply $g_i\le h$ and $g_i+b_{l|i}\le h$, also with $i,l$ reversed. This argument uses the original final batch, even when a final test of a fixed bit varies in another group.

\paragraph{Finite check.}
If $B$ reads $f_i$ distinct bits and $c_i$ core columns in group $i$, its first local cost together with the unary core tests is $f_i+c_i+p_i$ after redundant reads are removed. The local lower bound of 15 and $g_i\le h$ give
\[
 |B|-f_i-c_i+P-p_i\le2.
\]
Each $p_i\le2$, and summing gives $P\le3$. The preliminary quantity $|B|-f_i-c_i$ cannot decrease upon adding a test. This permits pruning while enumerating $B$. For each count vector retain only unary core choices satisfying $g_i\le h$ on every local reply. Then restrict to zero replies on those unary core tests as well. For each group list the possible surviving core masks, including the empty mask if applicable.

For every pair of groups compare each pair of masks on all common $B$ replies. Retain a mask pair only if both directed private-bit inequalities hold on every common reply. A feasible strategy would supply a compatible pair on each of the three sides. In fact at least one side is empty in every surviving case:
\[
\begin{array}{l|r|r|r|r}
 &\text{options}&\text{batches}&\text{with counts}&\text{empty side}\\\hline
\text{slot descriptions}&27&32,137&666&666\\
\text{distinct columns}&25&21,626&530&530
\end{array}
\]
The third numerical column counts $(B,(p_i))$ passing the local tests. The two descriptions removed in the second run duplicate the simultaneous reads of slots $(28,25)$ and $(29,26)$ on the last two groups. The first run already excludes every case. The programs are \code{vert.py} and \code{horizontal.py} in stage 149 and \code{triples.py} in the supplement.

\subsection{First batches of size 15 through 17}
Apply the large tests first within each component. For $b$ large tests let $A,B,E'$ count untouched groups, groups touched by just one free read, and groups touched only by two distinct free bits. Let $I$ count star triples disjoint in support from all other selected large tests. Enumerating subsets of the 40 descriptions through size four gives
\[
8b+4A+2B\ge36,\qquad 8b+4A+2B+E'+2I\ge38,
\]
with five exceptions to the first inequality only. These are partitions into four star triples, always including a vertical triple. For $b\ge5$ both inequalities are automatic.

Charge a smaller test one per touched group for supports of size at most two, and one half per touched group otherwise. This costs at most two per test. Deduct the charges from the group weights, retaining full groups at one, halves and $R,H$ residuals at one half, and quarters at one fourth for $j\ge16$. This is safe because a single half-charge on a previously untouched group leaves a half or a residual, and a group may be discarded once charges cover its weight.

For $j=15$ an exceptional partition must receive at least one unit of smaller-test charge. Otherwise the component is untouched or receives only a single $R$ read by the support rules. The branch positive only on a vertical triple contradicts the vertical obstruction. That unit on already removed groups repairs the deficit of four in the first inequality. Summing gives $W\ge36-2j=6$. For $j=16,17$ each isolated star triple must be touched by a small test by the triple obstructions. This saves a half-unit on its already removed support, accounting for $2I$. Thus $W\ge38-2j$.

The resulting checks are summarized below. The first admissible $k$ in each row is zero. To see the upper endpoints, let $w$ be the guaranteed weight in that row. Since a restricted group has weight at most one half, $a+z\le 2(m-w)$. For $j=15,16,17$ the right side of Lemma~\ref{impact} is consequently bounded by $6(m-4)$, $5(m-4)-4$ and $4(m-4)$, respectively. Divide by $m-4$ when positive and use integrality.
\begin{center}
\begin{tabular}{crrl}
\hline
$j$ & $W$ at least & Largest $k$ & Left side used in (\ref{cert})\\ \hline
15&6&6&$6\min(L_0,2L_1,2L_R)$\\
16&6&4&$6\min(L_0,2L_1,4L_2,2L_R)$\\
17&4&4&$4\min(L_0,2L_1,4L_2,2L_R)$\\ \hline
\end{tabular}
\end{center}
Here $L_R$ includes both residual types. It remains to justify the endpoint when $j=17,m=4$, where division by $m-4$ would be invalid. Then all four groups are full and equality is necessary throughout the lemma. Each test must either read a designated column on an aligned pair or vary in all four groups. In the latter case the type is four free reads or $H,R$ and two free reads. In the mixed case $H,R$ occupy the unique aligned pair, and the other two groups have the same parity as the $H$ group. They could receive only free reads throughout, making the core bound strict. Without mixed tests each group needs exactly one designated read for equality. Indeed, zero reads wastes the additive unit in the core bound, while two reads count the indicator in that bound only once. The four groups therefore form two aligned pairs, which cannot support four free reads by rule 4. Hence $k=2$, already covered.

All 25 integer comparisons for $j=14,\ldots,17$ in the two certificate tables are strict. Together with the earlier cases this excludes 33 tests and completes Theorem~\ref{main}.

\section{A comparison with the same test sizes and multiplicities}
Put $N=786,432$ and $K=49,152$. For each distinct positive set record its size and its multiplicity among physical labels. The following counts are obtained by comparing the actual columns, including the equal free-bit slots.
\begin{center}\small
\begin{tabular}{r|rrrrrrr}
\hline
Size&4,096&8,192&16,384&24,576&27,648&32,768&49,152\\ \hline
Multiplicity 1 &48&96&240&32&192&0&96\\
Multiplicity 2 &0&0&0&32&0&0&0\\
Multiplicity 3 &0&0&0&0&0&0&64\\
Multiplicity 7 &0&0&0&0&0&24&0\\
Multiplicity 10 &0&0&48&0&0&0&0\\ \hline
\end{tabular}
\end{center}
We construct a second system realizing this entire table. No claim is made about matching vertex degrees or pairwise intersection sizes.

\paragraph{Which first batches can attain 31?}
We first use only $N=16K$ and the size cap $K=49,152$. As in Section 4, fifteen negative replies leave at least $K>2^{15}$ targets, so even a sequential strategy needs 31 tests. Suppose a two-round strategy attains this bound. Write $b$ for its first batch size and $h=31-b$. We may pad shorter final batches with constant zeros for counting purposes.

If $b\le13$, at least $(16-b)K=(h-15)K$ targets give all zeros in the first batch. The last $h$ columns must assign distinct binary words to them using at most $hK$ ones. Charging seven ones per word and allowing every possible discount from words of weight below seven gives the necessary inequality
\[
 F(h)=7(h-15)K-hK-\sum_{i=0}^6(7-i)\binom hi\le0.
\]
By Pascal's identity the second forward differences of each binomial term are nonnegative, so $F$ is concave on the integers. But $F(18)=98,432$ and $F(31)=2,790,316$. This excludes the entire interval.

For $b\ge16$, any first reply occurs at most $2^h$ times. Relative to charging two ones per target in the first batch, only the zero reply and the $b$ singleton replies can give a discount. Thus
\[
 G(b)=2N-bK-(b+2)2^{31-b}\le0.
\]
The second forward difference of $(b+2)2^{31-b}$ is $b\,2^{29-b}$, so $G$ too is concave. Its endpoint values are $G(16)=196,608$ and $G(31)=49,119$. This leaves only 14 and 15. We next realize both possibilities while retaining the entire multiplicity table.

\paragraph{A balanced one-round code.}
With 64 tests, the $N$ distinct binary words of least total weight already require 3,207,147 ones, exceeding $64K=3,145,728$. This counts all words of weights zero through four and 107,311 words of weight five. A shorter code could be padded with zeros, so 65 is a lower bound.

Start with all subsets of 65 positions of size at most four. Remove 33,625 four-sets and add 97,191 five-sets as follows. Write four grids of five rows and four columns, placing $20a+4i+j$ modulo 65 in position $(i,j)$ of grid $a$, with all indices starting at zero. Remove the 20 rows and add the 16 columns. Their contributions cancel at each position. Also remove 517 full cyclic orbits of four-sets and add 1,495 full cyclic orbits of five-sets. A full orbit has 65 members. Skip orbits meeting the respective grid sets and take unused full orbits in lexicographic order of their least member. To see availability, the stabilizer order divides both the set size and 65. All four-sets therefore have full orbit. The only five-sets with smaller orbit are the 13 cosets of the subgroup of order five. There are 10,416 and 127,075 full orbits respectively, and the grid exclusions remove at most 20 and 16 of them. The grid rows are distinct, as are the columns, since their starting residues are distinct within each family and the step sizes 1 and 4 are units modulo 65. Each position now has
\[
\sum_{i=0}^3\binom{64}{i}-4\cdot517+5\cdot1495=K
\]
ones. The word count is $\sum_{i=0}^4\binom{65}i-33,625+97,191=N$. Index the resulting $N$ words by weight, then lexicographically by increasing position lists.

\paragraph{A two-round code on the same targets.}
Split this order into 16 consecutive blocks of $K$ targets. Test the first 15 blocks. Give the targets in each block the 16-bit representations of $0,\ldots,24,575$ followed by their bitwise complements in the same order. Each local column has 24,576 ones. For the last 12 blocks include the first 3,072 targets of the entire order in every local column. These extra positives lie outside the block being decoded. The second round asks just the 16 columns of the identified block.

The 65 columns differ on singleton words. Each has exactly one positive among the first 66 words, so none is a block indicator. Within a block the local columns are distinct, since the initial integer segment contains every power of two up to $2^{14}$ and starts at zero. Different blocks have different supports even with the common padding. The two schedules together use 80 distinct tests of size $K$, 64 of size 24,576 and 192 of size 27,648.

\paragraph{A second split on one system.}
Keep these tests. In the first round test just the first 14 blocks. If one is positive, use its existing local code, which needs 16 tests. Otherwise the last two blocks form one cell of size $2K$. On this cell use the 17-bit representations of $0,\ldots,K-1$ followed by their 17-bit complements, with zero entries outside the cell. The two halves have opposite leading bits, and every column has size $K$. The lower 16 columns vary within each half, and the leading column indicates the very last block, which was omitted from the first 15 indicators. These 17 columns are distinct from each other and from the 80 previous size-$K$ columns. For a schedule of constant length, a positive first branch can ask an extra unused test and ignore its answer. This gives both claimed splits.

\paragraph{Completing the profile.}
The original construction omits the 17 new columns. The augmented construction retains them and uses 97 of the 160 available size-$K$ columns. Complete each system separately by adding unused consecutive intervals of each required size in order of increasing start. There are at least $N-K+1$ possible starts per size, more than the total number of columns needed. Within each size, sort the supports by increasing $\sum_{i\in S}2^i$ for zero-based target indices and assign multiplicities in increasing order according to the table. This adds 536 or 519 distinct intervals, respectively. Both systems have 872 distinct columns and 1,608 labels. The common size cap preserves both lower bounds after completion, which proves Theorem~\ref{control}.

\section{Scope and reproducibility}
The comparison separates two aspects of the incidence matrix. The profile in Section 8 records the column sums after duplicate columns have been grouped. A feasible final batch must separate every pair of surviving rows in a given reply cell. Column sums alone do not indicate which pairs are separated. For instance, reading a free bit of one group can simultaneously reveal a bit of another only at the positions permitted by the test rules. This restriction drives the sharing bounds in Sections 5--7.

The value of the first opportunity to adapt is visible by comparing the savings $296-41=255$ and $65-31=34$. In the comparison system we can assign short local codes to entire blocks. Matching all test sizes and multiplicities leaves this distinction intact.

The restriction on first batch size uses only the number of targets and the size cap. The constructions and exact cost profiles refer to the particular systems defined here. Matching the distributions in Section 8 does not prescribe the number of positive tests through each target or the pairwise intersections. We have not classified the optimal adaptive strategies.

\appendix
\section{Certificate map and cross-checks}
\paragraph{One-round classification.}
The checker rebuilds the local choices from labelled coordinates and compares all 992 options across 120 locations with the stage 155 list. At each location it computes the distribution of replacements from every possible starting option, checking that the distribution is constant. It multiplies these local polynomials and verifies all 297 coefficients against the formulas of Theorem~\ref{designs}. The file \code{distance.csv} records both distributions.

\paragraph{Two rounds.}
The checker derives core costs from pairs of rows. It verifies the group locators, the three local schedules and the sharing restrictions. For each of the 3,907 light multisets it enumerates assignments of the bits read and all 16 core rows. It records the budget gaps for the 15 central first-batch sizes in \code{two\_round.csv} and checks them against stage 150. The other 26 sizes follow from the outer bounds in Section 5.

\paragraph{Reconstructing the four-round calculation.}
The second implementation derives the tests from the rules in Section 2. For each surviving group it stores $(j,F,V,S)$, where $F$ lists unset bits, $V$ lists bits fixed to one, and $S$ lists core rows. All other bits are fixed to zero. A free read removes its bit from $F$ and records its value, while a core read intersects $S$ with the appropriate column or its complement. The group contributes $2^{|F|}|S|$ targets. Equal tuples therefore correspond to equal subsets, even if reached by different histories. At the batch boundary, all previously read tests are constant on that subset. The file \code{residuals.csv} records the tuples and verdict for every indexed case. The checker compares the counts by prefix, size and number of groups with the 13 entries of the original audit after completing the rejection search.

\paragraph{Comparison systems.}
The checker reconstructs the original comparison and matches each support and multiplicity by its recorded digest and label count. It also builds the augmented system, checks injectivity within every decoded cell and records the roles of the columns in \code{original.csv} and \code{both.csv}. The two first-batch bounds are tabulated in \code{batches.csv}.

\paragraph{Archive guide.}

The computational supplement includes the following entry points. Stage numbers are archive identifiers. The main definitions and proof arguments are given above.
\begin{center}\small
\begin{tabular}{cll}
\hline
Stage&Entry point&Check\\ \hline
v1&\code{specification.py}&Expansion of the incidence rules\\
v1&\code{audit3.py}&Local choices and replacement counts\\
v1&\code{audit5.py}&Locators, local schedules and two-round bounds\\
v1&\code{audit6.py}&Product states and four-round rejection\\
v1&\code{audit8.py}&Both comparison systems and batch bounds\\
v1&\code{triples.py}&Triple obstructions and local gain bounds\\
v1&\code{audit7.py}&Independent price and profile checks\\
155&\code{classify.py}, \code{test155.py}&Equality choices, group separation, alternatives\\
151&\code{one.py}&One-round witness on every target\\
150&\code{bound150.py}, \code{two.py}&Two-round scores and witness\\
149&\code{check147.py}, \code{check148.py}&Full groups and short prefixes\\
149&\code{geometry.py}, \code{part1.py}, \code{part2.py}&Component bounds and prices\\
145&\code{lower.py}, \code{engine.py}&Residual rejection for four rounds\\
152&\code{audit152.py}, \code{trees152.py}&Core costs and consistency of all schedules\\
153&\code{check.py}&Comparison construction\\ \hline
\end{tabular}
\end{center}
\paragraph{Which rows are needed?}
The price vectors in Section 7 have seven test entries and up to $k+1$ reply entries. The following list specifies the subset of stored rows used in the proof. The last column counts strict comparisons, before applying Lemma~\ref{exception}.
\begin{center}
\begin{tabular}{llrr}
\hline
Source & Selection & Rows & Strict\\ \hline
\code{proof.csv}&\code{prefix13}, $0\le k\le7$ &8&8\\
\code{cert.csv}&$j=14,15$&15&15\\
\code{cert2.csv}&$j=16,17$&10&10\\
\code{bounds.csv}&G, $k=3,4$&2&2\\
\code{bounds.csv}&A and B, $5\le k\le9$&10&9\\ \hline
Total&&45&44\\ \hline
\end{tabular}
\end{center}
For example, at $j=14,k=5$ the prices are $(12,6,8,14,18,14,18)$ and $(13,3,1)$ followed by zeros. The test cap is 36. Hence the upper bound is $5\cdot36+13+5\cdot3+10=218$. The left side is 220. In contrast, the critical class B row gives $348\le353$ and requires the separate mark-counting argument. The stored differences are in units of the particular prices used and cannot be read as numbers of tests.

\paragraph{Second calculation.}
The Section 7 checker takes the stored prices as inputs and regenerates local scores without importing the original search or its fixed-cost table. For a subset $S$ of core rows form the collection $\mathcal D(S)$ of nonempty difference sets of pairs of rows. A separating projection hits every member. For any $E\in\mathcal D$ its minimum cost obeys
\[
  C(\varnothing)=0,\qquad
  C(\mathcal D)=1+\min_{j\in E}C(\{F\in\mathcal D:j\notin F\}).
\]
Every feasible solution must choose at least one position of $E$, and every term on the right constructs a feasible solution. We cache the resulting costs. For free bits the checker enumerates assignments for each multiset of orientation counts and counts replies directly. It computes test caps by projecting every support onto all subsets allowed by the indicated class. The files \code{review.csv} and \code{exception.csv} record the comparisons and the 15 local profiles used by Lemma~\ref{exception}.

\paragraph{Global checks.}
The replay checks all 65,536 core subsets by two methods. One covers pairs of distinct states by separating columns. The other excludes subsets containing two states in the same projection fibre. For each of the five schedules it regenerates answers for all $N$ targets, checks that equal prior transcripts induce identical ordered batches, and checks injectivity of complete transcripts. The identification certificates use exact integer and rational comparisons. These are internal computational checks. The second implementation uses the same instance and price inputs. External reproduction remains desirable.

\paragraph{Data and authorship note.}
The computational supplement contains the instance, verification programs, certificate tables and checksums. OpenAI's ChatGPT was used extensively to develop arguments, write and run verification code, and draft the manuscript. The computations are internal checks and have not been independently reproduced by a third party.

\end{document}